\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage[margin=1.1in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\newcommand{\var}{\operatorname{var}}
\newcommand{\N}{\mathbb N}
\newcommand{\cc}{2^{\aleph_0}}

\title{Mal'cev theories of varieties of groups}
\author{Chris Ozols}
\date{December 24, 2026}

\begin{document}

\begin{abstract}
Problem 9.61 of the Kourovka Notebook, posed by D.~M.~Smirnov, asks for the cardinality of the set of $S$-equivalent varieties of groups. Both the number of Mal'cev theories of varieties of groups and the greatest number of varieties with the same theory are $\cc$. In fact, for one positive integer $e$, there are $\cc$ theories each shared by $\cc$ varieties of exponent dividing $e$. The results have been checked in Lean~4 assuming two group constructions of Ol'shanskii and of Adian and Atabekyan. The proofs were found by AI systems, as described in Section~\ref{sec:provenance}.
\end{abstract}

\maketitle

\section{Introduction}

D.~M.~Smirnov posed Problem 9.61 of the Kourovka Notebook~\cite[p.~36]{Kou}.
\begin{quote}
Two varieties are said to be {\it
$S$-equiva\-lent\/} if they have the same Mal'cev theory
(D.\,M.\,Smirnov, {\it Algebra and Logic}, \textbf{22}, no.\,6
(1983), 492--501). What is the cardinality of the set of
$S$-equiva\-lent varieties of groups?
\end{quote}
Smirnov calls an equivalence class a \emph{Mal'cev layer}~\cite[p.~694]{Smi83}. As no layer is specified, we read the question as asking how large a family of pairwise $S$-equivalent varieties can be. Smirnov's discussion of the number of layers~\cite[p.~701]{Smi83} suggests a second reading, asking how many layers there are. We answer both questions, restricting the equivalence relation to group varieties.

\begin{theorem}\label{thm:main}
There are $\cc$ Mal'cev layers, and the greatest cardinality of a layer is $\cc$. More precisely, there is a positive integer $e$ such that $\cc$ layers each contain $\cc$ distinct varieties of exponent dividing $e$. The variety defined by $x^2=1$ is nontrivial and is alone in its layer.
\end{theorem}

Smirnov~\cite[Corollary~3.1]{Smi84} proved that there are $\cc$ Mal'cev theories for varieties of algebras of arbitrary signature. Ol'shanskii~\cite[Theorem~A]{Ols} proved that there are $\cc$ group varieties. Neither count gives a lower bound of $\cc$ for the number of layers of group varieties. For the size of a layer, a countably infinite family follows from a construction of Cooper~\cite{Coo}, as we show in Section~\ref{sec:conditions}.

We use the finite groups and separating words in Ol'shanskii's proof. For each group we form a wreath product and a central extension of it, using the extensions of free Burnside groups constructed by Adian and Atabekyan~\cite{AA}. One group word gives a new multiplication turning every extension into a direct product. This lets us vary the choice of extensions within a layer. To distinguish the layers we study how an arbitrary multiplication given by a word affects the regular action in a wreath product.

\section{Strong Mal'cev conditions}\label{sec:conditions}

A group variety is the class of all groups satisfying a given set of laws $w=1$. We write $\var(\mathcal C)$ for the variety defined by the laws common to a family $\mathcal C$ of groups. Varieties are closed under subgroups and direct products since words are evaluated by restriction and coordinatewise.

Smirnov~\cite[\S1, (1)]{Smi83} defines the Mal'cev theory $T_s(V)$ using Taylor's strong Mal'cev conditions. Such a condition specifies a finite list of equations between terms in finitely many auxiliary operation symbols. It belongs to $T_s(V)$ if we can substitute group words without parameters for the symbols so that all the equations hold identically throughout $V$. One choice of words must work for all equations and all groups in $V$.

We may use $k>0$ variables and operations all of arity $k$. For a constant use a unary operation $u$ with $u(x)=u(y)$, as in \cite[proof of Theorem~2, (6)]{Smi83}. A constant word operation is $1$, by evaluation at $1$. Take $k$ at least as large as the number of variables and all the arities. Replace each $a$-ary symbol by a $k$-ary one, repeating the last argument $k-a$ extra times. The original witnesses can ignore the extra arguments, and the same repetition converts witnesses back to arity $a$.

For a group law $L$ let $\Phi_L$ be the strong condition asking for a multiplication, an inverse and a constant satisfying the group axioms and $L$. These are finitely many equations, since the axioms require only associativity, a two-sided identity and two-sided inverses. If the multiplication is $x*y=w(x,y)$, then for every commuting pair $x,y$ in the original group,
\begin{equation}\label{eq:commute}
 x*y=w(x,1)w(1,y)=xy.
\end{equation}
Indeed the letters in $x$ and $y$ can be collected separately, and the new identity is $1$. Thus powers and inverses are unchanged. Subgroups remain subgroups, and homomorphisms between groups with the same choice of terms preserve the new operations.

\begin{lemma}\label{lem:transfer}
Let $U\subseteq V=\var(\mathcal C)$ be group varieties. Suppose that fixed group terms for multiplication, inverse and identity turn every member of $\mathcal C$ into a group in $U$. Then $T_s(V)=T_s(U)$.
\end{lemma}
\begin{proof}
Any witnesses in $V$ work in $U$. Conversely, in witnesses for a condition in $U$ replace each group operation by the corresponding fixed term. Evaluation of the resulting words on any member of $\mathcal C$ is evaluation of the original witnesses in the new group. Hence all the required identities hold on $\mathcal C$, and therefore on $V$.
\end{proof}

\subsection*{An example in class two}
For an odd prime $p$ let $V_p$ consist of the groups of class at most two with $[x,y]^p=1$, where $[x,y]=xyx^{-1}y^{-1}$. Use Cooper's operation~\cite[\S6.4, Theorem~9]{Coo}
\[
 x*y=xy[x,y]^h,\qquad h=(p-1)/2.
\]
Since commutators are central, expansion gives $[xy,z]=[x,z][y,z]$ and $[x,yz]=[x,y][x,z]$. Thus $(x*y)*z$ and $x*(y*z)$ both equal $xyz([x,y][x,z][y,z])^h$. The identity and inverses are unchanged, and $y*x=xy[x,y]^{-1-h}=x*y$. Since $V_p$ contains all abelian groups, it has the same theory as the variety of abelian groups by Lemma~\ref{lem:transfer}.

The $V_p$ are distinct. In the upper unitriangular group of degree three over $\mathbb F_p$, matrices $X,Y$ with first superdiagonals $(a,b),(c,d)$ satisfy $XY=YX+(ad-bc)E_{13}$. Thus $[X,Y]=1+(ad-bc)E_{13}$ is central and has order $p$ when $ad-bc\ne0$. This group belongs to $V_p$ and to no other $V_q$ in the family.

For odd $n$ the same calculation with $h=(n-1)/2$ gives de la Pe\~na's example~\cite[Exercise~11.126(5)]{FMMT}. Within the variety of exponent dividing $n$, the groups of class at most two and the abelian groups give $S$-equivalent varieties, since the new powers are the old ones.

\section{The groups}\label{sec:groups}

\begin{lemma}[Ol'shanskii]\label{lem:ols}
There are finite groups $F_i$, $i=1,2,\ldots$, of exponent dividing a common positive integer $d$, and words $v_i$ such that
\begin{equation}\label{eq:independent}
 F_j\models v_i=1\quad(j\ne i),\qquad F_i\not\models v_i=1.
\end{equation}
\end{lemma}
\begin{proof}
We use the groups $S_i$ in the proof of Ol'shanskii's Lemma~1~\cite[pp.~382--383]{Ols}. His Proposition in \S4 supplies finite groups $T_i$ satisfying hypotheses a), b) and c) of that lemma. They belong to a locally finite variety $\mathcal U$, each has a least nontrivial normal subgroup, and no $T_i$ is a quotient of a subgroup of another $T_j$. For a fixed prime $p$ not dividing the exponent of $\mathcal U$, he takes $S_i=M_i\rtimes T_i$, where $M_i$ is a faithful irreducible $\mathbb F_p T_i$-module. It is finite since the orbit of any nonzero vector spans it. He proves that the groups $F_i=S_i$ lie in one locally finite variety and that for $N\ge i$,
\[
 F_i\notin\var\{F_j:1\le j\le N,\ j\ne i\}.
\]
In a locally finite variety every finitely generated member is finite. Such a variety has bounded exponent. Otherwise, for each $k\ge1$ we could choose a member with an element $x_k$ such that $x_k^k\ne1$. The tuple $(x_k)$ would generate an infinite cyclic subgroup of their product.

This gives the common bound $d$. For $k\ge1$ take the direct product of one copy of $F_j$ for every pair $(j,\mathbf a)$ with $\mathbf a\in F_j^k$. The tuples $g_t$ with entry $a_t$ at $(j,\mathbf a)$, $1\le t\le k$, generate a finite subgroup by local finiteness. Its elements are precisely the tuples of simultaneous values of words in $k$ variables.

Fix $i$ and take $k=|F_i|$. For each $N\ge i$ there is a word that is a law on the other groups up to $N$ and fails on $F_i$. By identifying variables assigned the same element in a failing evaluation, we can use just $k$ variables. Some tuple of simultaneous values occurs for arbitrarily large $N$. Any word giving this tuple has property~\eqref{eq:independent}, as asserted also in \cite[p.~389]{Ols}.
\end{proof}

Fix $F_i,v_i,d$ as in Lemma~\ref{lem:ols}. Choose distinct primes $n,r>\max\{d,665\}$. Write $C_t$ for a cyclic group of order $t$, put $D=C_r^3$, and let $B=B(2,n)$ be the quotient of the free group on two generators by the normal subgroup generated by all $n$-th powers. Each free generator has image of order $n$, since it can be sent to a generator of $C_n$.

\begin{lemma}\label{lem:defect}
Put $M=dn$ and $\Delta(x,y)=(xy)^M y^{-M}x^{-M}$. There is a two-generator group $H$ with $D\le Z(H)$ and $H/D\cong B$ in which some $a,b\in H$ satisfy
\begin{equation}\label{eq:bad}
 1\ne\Delta(a,b)\in D.
\end{equation}
\end{lemma}
\begin{proof}
Adian and Atabekyan~\cite[p.~1679, (1.7) and Theorem~1, parts~3 and~4]{AA} give the extension $H=A_D(2,n)$. The rank is greater than one, $n$ is odd and greater than $665$, and $D$ is abelian and at most countable. We can complete a finite generating list for $D$ by identities. Relation (1.7) expresses each listed generator as the $n$-th power of a word in the two other generators.

Since $B$ has exponent $n$, the map $x\mapsto x^M$ takes $H$ into $D$. On $D$ it is bijective because $r\nmid M$. If it were a homomorphism, its image $D$ would be generated by two elements, which is impossible since $D$ has dimension three over $\mathbb F_r$. This proves~\eqref{eq:bad}.
\end{proof}

Fix $H,a,b$ as in Lemma~\ref{lem:defect}. Let $F_i$ act on direct powers indexed by $F_i$ by moving the entry at $h$ to $sh$ under $s\in F_i$. Put
\[
 K_i=\biggl\{(z_h)\in D^{F_i}:\prod_{h\in F_i}z_h=1\biggr\},\qquad
 G_i=(H^{F_i}/K_i)\rtimes F_i,\qquad
 Q_i=B^{F_i}\rtimes F_i.
\]
The coordinate product on $D^{F_i}$ is a surjective homomorphism to $D$ invariant under $F_i$. Thus $K_i$ is central in $H^{F_i}$ and invariant under $F_i$. Applying $H\to B$ in every coordinate gives a surjection
\[
 \pi_i\colon G_i\longrightarrow Q_i,\qquad
 D_i=\ker\pi_i=D^{F_i}/K_i\cong D.
\]
The subgroup $D_i$ is central in $G_i$, since the induced action on the coordinate product is trivial. A tuple in $D^{F_i}$ with just one nonidentity entry survives modulo $K_i$.

We call the first factor of each semidirect product its base. Every $d$-th power in $Q_i$ lies in its base, of exponent $n$. Thus $Q_i$ has exponent dividing $M$, and every $M$-th power in $G_i$ lies in $D_i$. On the base of $G_i$ even the $n$-th powers lie in $D_i$, since $\pi_i$ maps it into $B^{F_i}$.

\section{Varieties with the same theory}\label{sec:layers}

For $J\subseteq I\subseteq\N=\{1,2,\ldots\}$ put
\[
 V_{I,J}=\var\bigl(\{D\}\cup\{Q_i:i\in I\}\cup\{G_j:j\in J\}\bigr),
 \qquad U_I=V_{I,\varnothing}.
\]
All these varieties have exponent dividing $Mr$.

\begin{lemma}\label{lem:same}
For $J\subseteq I\subseteq\N$ we have $T_s(V_{I,J})=T_s(U_I)$.
\end{lemma}
\begin{proof}
Choose a multiple $k$ of $M$ congruent to $1$ modulo $r$, possible since $r\nmid M$. Use the multiplication
\[
 x\circ y=(xy)^{1-k}x^ky^k
\]
and the usual inverse and identity. This is the original product on each $Q_i$, since all $k$-th powers there are trivial, and on $D$, by commutativity.

On $G_i$ the map
\[
 x\longmapsto (\pi_i(x),x^k)\in Q_i\times D_i
\]
is bijective. Indeed, $x^k\in D_i$, and as $z$ runs over $D_i$ we have $(xz)^k=x^kz$, so the second coordinate runs over $D_i$ exactly once on each fiber. Since $Q_i$ has exponent dividing $k$, the first coordinate of $x\circ y$ is $\pi_i(x)\pi_i(y)$. By centrality of $x^k,y^k$ the second is
\[
 (x\circ y)^k=\bigl((xy)^k\bigr)^{1-k}(x^ky^k)^k=x^ky^k,
\]
since $k$-th powering fixes $D_i$. The map also preserves inverses and the identity. Thus the new group is isomorphic to $Q_i\times D_i$. For $i\in J$ this product belongs to $U_I$ since $J\subseteq I$ and $D_i\cong D$. Now apply Lemma~\ref{lem:transfer}.
\end{proof}

\begin{lemma}\label{lem:distinct}
Let $J\subseteq I\subseteq\N$ and $i\in\N$. With $z,y$ distinct variables absent from $v_i$, the law
\begin{equation}\label{eq:detectJ}
 \Delta\bigl([v_i(\mathbf x)^n,z],y\bigr)=1
\end{equation}
holds in $V_{I,J}$ if and only if $i\notin J$.
\end{lemma}
\begin{proof}
The word $\Delta$ is trivial on $D$ by commutativity and on every $Q_j$ by the exponent bound. For $j\ne i$ every $v_i$-value in $G_j$ projects to $1$ in $F_j$ by~\eqref{eq:independent}. Its $n$-th power therefore lies in $D_j$ and commutes with $z$. This proves the law when $i\notin J$.

In the copy of $F_i$ in $G_i$, choose $\mathbf x$ with $v_i(\mathbf x)\ne1$. Then $t=v_i(\mathbf x)^n\ne1$, since $\gcd(n,d)=1$. Take $z$ and $y$ in the base represented by the entries $a^{-1}$ and $b$, respectively, at coordinate $1$ and identities elsewhere. Conjugating $z$ by $t$ moves its entry to $t$. Hence $[t,z]$ is represented by $a$ at $1$ and $a^{-1}$ at $t$, with all other entries trivial. Since $\Delta(a^{-1},1)=1$, the value of the left side of~\eqref{eq:detectJ} is represented by $\Delta(a,b)$ at $1$ alone. By~\eqref{eq:bad} this tuple is outside $K_i$. Thus the law fails on $G_i$, proving the converse.
\end{proof}

\section{Distinguishing the theories}\label{sec:regular}

To distinguish $T_s(U_I)$ for different $I$ we need to allow every possible choice of terms in $\Phi_L$.

\begin{lemma}\label{lem:regular}
Let $F$ be a finite group of exponent dividing $d>0$ and $n$ a prime not dividing $d$. Let $A=\mathbb F_n^F$ with basis $(e_t)_{t\in F}$, and let $F$ act by $\lambda_s e_t=e_{st}$. Put $W=A\rtimes F$. If group terms define a group structure $*$ on $W$, then the subgroup $F$ with the induced multiplication $*$ is isomorphic to $F$ with its original multiplication.
\end{lemma}
\begin{proof}
By~\eqref{eq:commute}, $A$ retains its addition. The projection to $F$ is still a homomorphism with kernel $A$. Thus conjugation gives a homomorphism
\[
 \rho\colon (F,*)\longrightarrow \operatorname{GL}(A),\qquad
 \rho_s(a)=s*a*s^{-1},
\]
since additive maps are linear over the prime field.

Suppose $\rho_s=1$. For any $a\in A$ the original conjugate $asa^{-1}$ projects to $s$, so $asa^{-1}=b*s$ for some $b\in A$. Its $d$-th power is $1$ for both multiplications. Since $b$ and $s$ commute for $*$ and $s^d=1$, this gives $db=0$, whence $b=0$. Thus $asa^{-1}=s$ for all $a\in A$, and $e_s=\lambda_s e_1=e_1$. This proves faithfulness.

There is a Laurent polynomial $P\in\mathbb F_n[X,X^{-1}]$, independent of $s$, such that $\rho_s=P(\lambda_s)$. Indeed, write $s*a*s^{-1}$ as a word in $s,a$ for the original multiplication. Move the letters in $s$ to the right. Each occurrence of $a^{\pm1}$ contributes $\pm\lambda_s^j a$, where $j$ is the exponent sum of $s$ preceding that occurrence. The final power of $s$ is $1$, as is seen by setting $a=0$. Since powers are unchanged,
\begin{equation}\label{eq:power}
 P(\lambda_s^h)=\rho_{s^h}=\rho_s^h=P(\lambda_s)^h\qquad(h\ge1).
\end{equation}

Fix $s$ of order $m$. A Laurent polynomial vanishes at $\lambda_s$ exactly when it is zero modulo $X^m-1$. Indeed, reduce exponents modulo $m$ and apply the resulting operator to $e_1$. The vectors $e_{s^j}$ for $0\le j<m$ are distinct basis vectors.

Work in a field over which $X^m-1$ splits, obtained by adjoining roots successively by taking quotients of polynomial rings by irreducible factors. There are $m$ distinct roots, since the derivative $mX^{m-1}$ is nonzero at each root. For each prime power $\ell^a$ exactly dividing $m$, some root is not a root of $X^{m/\ell}-1$, by degree. Raising it to $m/\ell^a$ gives a root of order $\ell^a$. Their product $\zeta$ has order $m$, since these orders are pairwise coprime. For $m=1$ take $\zeta=1$.

Now $P(\lambda_s)^m=1$, so $P(\zeta)^m=1$ by the polynomial criterion above. Write $P(\zeta)=\zeta^c$. Applying the same criterion to~\eqref{eq:power} gives
\[
 P(\zeta^h)=P(\zeta)^h=\zeta^{ch}\qquad(1\le h\le m).
\]
Thus the remainder of $P(X)-X^c$ modulo $X^m-1$ has degree less than $m$ and vanishes at $m$ distinct roots. It is zero, so $\rho_s=\lambda_s^c\in\lambda(F)$. The faithful image of $(F,*)$ in $\lambda(F)$ has order $|F|$ and hence equals $\lambda(F)\cong F$.
\end{proof}

\begin{lemma}\label{lem:recover}
For $I\subseteq\N$ and $i\in\N$, let $L_i$ be the law $v_i(\mathbf x)^{nr}=1$. Then $\Phi_{L_i}\in T_s(U_I)$ if and only if $i\notin I$.
\end{lemma}
\begin{proof}
If $i\notin I$, every $v_i$-value on $Q_j$ for $j\in I$ belongs to the base by~\eqref{eq:independent}, so its $n$-th power is $1$. Also $D$ has exponent $r$. Thus the original operations witness $\Phi_{L_i}$ in $U_I$.

If $i\in I$, using the same subgroup $C_n\le B$ in each coordinate gives a subgroup $C_n^{F_i}\rtimes F_i$ of $Q_i\in U_I$. Any witnesses would restrict to this subgroup. By Lemma~\ref{lem:regular} their restriction to $F_i$ would give a group isomorphic to $F_i$ satisfying $L_i$. But a nonidentity $v_i$-value in $F_i$ stays nonidentity on raising it to $nr$, since $\gcd(nr,d)=1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
There are only countably many group words in countably many variables. Since each variety is determined by its set of laws, there are at most $\cc$ varieties. This bounds both the number of layers and the size of every layer.

There are $\cc$ infinite sets $I\subseteq\N$, since we may take all even integers and any set of odd integers. By Lemma~\ref{lem:recover} they give distinct theories. For each such $I$ there are $\cc$ choices of $J\subseteq I$. Lemmas~\ref{lem:same} and~\ref{lem:distinct} give distinct varieties $V_{I,J}$ in the layer of $U_I$, all of exponent dividing $e=Mr$.

Finally let $V$ be the variety defined by $x^2=1$. It contains $C_2$. If $T_s(W)=T_s(V)$, then $W$ is nontrivial since the condition $x=y$ fails in $V$. Also $W$ satisfies $\Phi_{x^2=1}$, so $W\subseteq V$ by preservation of powers. Hence $W$ contains $C_2$ as a subgroup of a nontrivial member. In $V$ we have $xy=(xy)^{-1}=yx$. Any law of $C_2$ has even exponent sum in each variable, by setting all other variables equal to $1$. It therefore holds in $V$. Thus all laws of $W$ hold in $V$, proving $W=V$.
\end{proof}

\section{Formal verification and provenance}\label{sec:provenance}

\subsection*{Lean}
Theorem~\ref{thm:main} has been checked conditionally in Lean~4 (version 4.35.0) with Mathlib (commit \texttt{56a00585}). The proof uses no axioms besides \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. In the formal statement a variety is its full set of laws on countably many letters. Strong conditions use $k>0$ variables and $k$-ary symbols as in Section~\ref{sec:conditions}.

For groups in any universe, given the two cited group constructions, the number of realized strong Mal'cev theories of varieties of groups and the greatest size of a class of $S$-equivalent varieties are both the cardinality of the power set of $\N$. For one positive $d$, continuum many theories each have continuum many distinct varieties of exponent dividing $d$. The variety of groups of exponent dividing $2$ is nontrivial and is $S$-equivalent only to itself.

The first hypothesis is the existence of a sequence of finite groups in one locally finite variety as in \cite[Lemma~1, proof]{Ols}. Each group lies outside the variety generated by the others in any finite initial segment containing it. The step from finitely many of the other groups to all of them is proved in Lean.

The second assumes that for all $m>1$, odd $n\ge665$ and at most countable abelian $D$, some $m$-generator group maps onto the free Burnside group $B(m,n)$ with central kernel isomorphic to $D$. Adian and Atabekyan~\cite[Theorem~1, parts~3 and~4, and (3)--(7) of the preprint]{AA} give this with $D$ the whole center.

Neither construction is proved in Lean. The formal proof uses different varieties, a countable direct sum of copies of $C_r$ in place of $C_r^3$ and a different wreath product argument. It does not verify the family $V_{I,J}$, Lemma~\ref{lem:regular} or the class two examples in Section~\ref{sec:conditions}. The files are available at \url{https://coldharvest.io/run/114}.

\subsection*{Use of AI}
The mathematics in this paper was produced by AI systems, as follows.
\begin{itemize}
\item Claude Opus 5.6 (Anthropic) wrote an outline of a different proof that there are $\cc$ layers. Lemma~\ref{lem:regular} uses its idea of describing a multiplication given by a word with Laurent polynomials.
\item GPT-6.3 Astra (OpenAI), given that outline, wrote and criticized the proof in run 114 of ColdHarvest, a public record of AI attempts on open problems. The outline and the proof are both on the page of that run.
\item GPT-6.3 Astra drafted the text of this paper from those sources. Claude Opus 5.6 checked the draft.
\end{itemize}
The author built ColdHarvest and directed the work. To our knowledge, no human expert has checked the proofs.

\subsection*{Earlier work}
Smirnov~\cite[Lemma~1]{Smi99} proved that the variety of abelian groups of exponent dividing $n$ is representable in the variety of those of exponent dividing $m$ if and only if $m$ divides $n$. So for distinct positive integers $m$ and $n$ these varieties lie in different layers. Indeed, both are finitely based, and if they had the same theory then each would be representable in the other~\cite[Theorem~2]{Smi83}, so that $m\mid n$ and $n\mid m$. Section~\ref{sec:conditions} gives the countable lower bound from Cooper's construction~\cite{Coo}. We know de la Pe\~na's example from \cite[Exercise~11.126(5)]{FMMT}. We found no earlier answer to Problem 9.61 in searches through December 24, 2026, but those searches were not exhaustive. The edition of the Kourovka Notebook dated December 14, 2026 lists the problem without a solution. We would be glad to hear of any work that we missed.

\end{document}